\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\B}{\mathcal B}
\title{A sharp noise threshold for mixtures of two-character responses on four phases}
\author{John Tripodo}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine how much constant noise allows normalized four-phase
intensity to be expressed as a mixture of bounded continuous functions
of two integer characters. A signed measure on 27 points forces noise
at least $1/7$. We attain this bound by averaging two explicit
trigonometric polynomials over permutations. Their ranges admit an
integer certificate with 53 terminal squares. We also derive bounds
for arbitrary numbers of phases.
\end{abstract}
\section{The model}
Let $\T=\mathbb R/(2\pi\mathbb Z)$ and let $X_d$ be $\T^d$ modulo
common phase shifts. An atom is $h(A\theta)$, where $A$ has two
integer rows of length $d$, each summing to zero, and
$h:\T^2\to[0,1]$ is continuous. Let $\B_2(d)$ be the uniform closure
of their convex hull. For $0\le\lambda\le1$ write
\[
 p_\lambda(\theta)=(1-\lambda)d^{-2}
 \left|\sum_{k=1}^d e^{i\theta_k}\right|^2+\lambda/2.
\]
\textbf{Theorem.} $p_\lambda\in\B_2(4)$ exactly when
$\lambda\ge1/7$. At equality a mixture of at most 48 atoms suffices.

The restriction concerns the number of integer characters used by
each component separately. No restriction on their frequencies is needed.
The quotient is identified with $\T^3$ by subtracting the first phase
from every phase. In this gauge, each of the two modes has three
arbitrary integer coefficients: the omitted coefficient is minus
their sum. This gives an exact, rather than approximate, identification
of the atom sets.

This problem is related to generalized ridge-function approximation,
where a multivariate response is built from components depending on
lower-dimensional linear maps~\cite{Pinkus}. Here each component has
a bounded range and the combination is convex. Unrestricted linear
approximation or span results do not settle this constrained threshold.

\section{Separation on a subgroup}
Represent points of the ternary subgroup by $2\pi(0,x,y,z)/3$,
where $(x,y,z)\in\F_3^3$. Let $n_r$ count entries of $(0,x,y,z)$
equal to $r$. Define a signed measure $W$ by the following point masses.
\[
\begin{array}{c|rrrr}
\text{nonzero multiplicities}&4&31&22&211\\\hline
\text{point count}&1&8&6&12\\
4W&4&1&1&-2
\end{array}
\]
Thus $\langle W,1\rangle=-3/2$ and
$\langle W,p_0\rangle=15/8$, using
$p_0=(3\sum n_r^2-16)/32$.

Every pair of characters has a common nonzero kernel vector
on this subgroup by rank-nullity. An atom is constant on each
parallel line in that direction, so its score is at most the sum of
positive line masses. Permutation of the four positions followed by
recentering, and simultaneous negation, preserve $W$. They reduce
the 13 directions to three types by multiplicities. Here are the
numbers of lines of each mass, obtained by summing $4W$ at
$v,v+u,v-u$ for the nine $v$ with first coordinate zero.
\[
\begin{array}{c|rrrrr}
 u\ \backslash\ \text{mass in units of }1/4&-6&-3&0&3&6\\\hline
 (1,0,0)&2&0&6&0&1\\
 (1,1,0)&0&4&4&0&1\\
 (1,2,0)&0&4&3&2&0
\end{array}
\]
In every case the ceiling is $3/2$. The bound passes through
convex combinations and uniform limits by finite support. Consequently
$(1-\lambda)15/8-3\lambda/4\le3/2$, or $\lambda\ge1/7$.

\section{Construction at equality}
Write $C_{m,n}=\cos(mu+nv)$ and put
\begin{align*}
 A_j&=C_{0,j}+C_{j,-j}+C_{j,0},\\
 B_j&=C_{j,-2j}+C_{j,j}+C_{2j,-j},\qquad
 D_j=C_{0,j}+C_{j,-j},\\
 E&=C_{3,1}+C_{4,-1}-C_{1,2}-C_{3,-2}.
\end{align*}
Use two responses, with sums over $1\le j\le3$,
\begin{align*}
 h_0&=128153/525000+\sum_j(a_jA_j+b_jB_j),\\
 h_1&=3121/75000+\sum_j(c_j C_{j,0}+d_jD_j)+621E/200000.
\end{align*}
The coefficient vectors are
\begin{align*}
 a&=(35033/175000,-2467/350000,-37/60000),\\
 b&=(239123/18900000,60877/18900000,-1/18750),\\
 c&=(7401/175000,7401/350000,37/20000),\\
 d&=(-239123/12600000,-60877/12600000,1/12500).
\end{align*}
In both responses take $u=\theta_3-\theta_4$. For $h_0$ take
$v=\theta_2-\theta_4$ and for $h_1$ take
$v=\theta_1-2\theta_2+\theta_3$.

Average the sum over all 24 permutations of the phases.
Up to permutation and sign the frequencies in $A_j$ and $C_{j,0}$
are $(j,-j,0,0)$, those in $B_j,D_j$ are $(-2j,0,j,j)$,
and all four in $E$ are $(-4,-1,2,3)$. Thus $E$ cancels.
Since $3a+c=(9/14,0,0)$ and $3b+2d=0$, the average is
\[
 2/7+(9/14)\frac16\sum_{r<s}\cos(\theta_r-\theta_s)=p_{1/7}.
\]
Put $(w_0,w_1)=(86913,13087)/100000$. The range check below
proves $0\le h_i\le w_i$, so take the responses $h_i/w_i$
with weights $w_i/24$ for each permutation. Mixing with the
constant atom $1/2$ covers the remaining interval.
\section{An exact range certificate}
Set $X=\cos(u/2)$ and $Y=\cos(v-u/2)$. Each response is invariant
under $v\mapsto u-v$, as can be seen by replacing $(m,n)$ by
$(m+n,-n)$ up to simultaneous sign. Averaging the two expressions
therefore replaces each $C_{m,n}$ by
$T_{|2m+n|}(X)T_{|n|}(Y)$, where
$T_0=1,T_1=x,T_{k+1}=2xT_k-T_{k-1}$.
The two indices have equal parity. By central symmetry it suffices
to test $[0,1]\times[-1,1]$.

For reproducibility, the following finite computation specifies all
arithmetic and the stopping rule. Clear positive denominators for each
polynomial $P$ in the table below. On
$[a/D,b/D]\times[c/D,e/D]$, with $(m,n)$ the degrees in $X,Y$,
test every coefficient of
\[
 [D(1+s)]^m[D(1+t)]^n
 P\left(\frac{a+bs}{D(1+s)},\frac{c+et}{D(1+t)}\right)
\]
for nonnegativity. This suffices by taking $s,t\ge0$ and extending
to the boundary by continuity. For instance each monomial $X^i$
contributes the factor $D^{m-i}(a+bs)^i(1+s)^{m-i}$.

For the lower bound on $h_1$ there is a stationary zero at
$(1/2,1/2)$. Direct substitution gives $P=P_X=P_Y=0$ there.
The same coefficient test on $K=[31/64,33/64]^2$ passes for each
of $P_{XX}\pm P_{XY}$ and $P_{YY}\pm P_{XY}$.
Hence each diagonal entry dominates the absolute off-diagonal
entry. The Hessian is positive semidefinite by $2|ab|\le a^2+b^2$.
Restricting to segments from the stationary zero gives $P\ge0$
throughout $K$.

Start with the two unit squares. Accept a square when the
coefficient test passes. If it fails for $h_1$ and the square is
contained in $K$, accept by convexity. Otherwise quarter the square
and repeat. The resulting counts by reciprocal side length are
\[
\begin{array}{c|rrrrrrr|r}
 &1&2&4&8&16&32&64&\text{by convexity}\\\hline
 h_0&1&3&4&0&0&0&0&0\\
 w_0-h_0&2&0&0&0&0&0&0&0\\
 h_1&0&6&6&6&6&6&6&2\\
 w_1-h_1&1&4&0&0&0&0&0&0
\end{array}
\]
The final column counts two additional squares of side $1/64$.
The accompanying \texttt{check\_square.py} performs the integer
tests and independently compares every Fourier coefficient.

\paragraph{A derivative-free check of the equality quadrant.}
An independent certificate replaces the Hessian check and the many
subdivision tiles for $h_1$ in $[0,1]^2$. With $0\le u,v\le1$,
use the eight charts
\[
 (X,Y)=((1+\sigma u)/2,(1+\tau uv)/2)
 \quad\hbox{or}\quad ((1+\sigma uv)/2,(1+\tau u)/2).
\]
The signs satisfy $\sigma,\tau\in\{\pm1\}$. They cover the quadrant: take $u=\max(|2X-1|,|2Y-1|)$ and $v$ to
be the smaller absolute value divided by $u$, or zero if $u=0$.
After substitution each chart's polynomial is $u^2$ times a
polynomial with strictly positive Bernstein coefficients. This is
an exact binomial expansion and uses the same rational coefficients
as the original certificate. Four half-unit squares certify the
opposite-sign quadrant. The four range tests then take 27 total
charts or squares. Both certificates agree on the endpoint.

\section{More phases}
Let $\lambda_d$ denote the least admissible noise, which exists by
closedness. For $d\ge4$ let $n_1,\ldots,n_4$ be positive integers
summing to $d$ and differing by at most one. Put $q=\sum n_i^2/d^2$.
Then
\[
 \frac{6-18q}{15-18q}\le\lambda_d\le\frac{8d-26}{17d-26}.
\]
Indeed, repeating each of four phases $n_i$ times pulls atoms back to
atoms. Each pair cosine has score $3$ under $W$ by symmetry and the
four-phase score computed above. Thus the pulled-back noiseless score
is $-3q/2+3(1-q)$, giving the lower bound. Conversely average the
four-phase construction uniformly over four-element subsets.
The result is $2/7$ plus $9/14$ times the mean pair cosine.
Give this function weight $14(d-1)/(17d-26)$ and the zero atom
the remaining weight. Comparing the constant and cosine coefficients
gives the stated upper bound.

\paragraph{Formal verification scope.}
The Lean artifact checks both
directions of the four-phase threshold, with the model represented in the
phase-zero gauge. It does not certify the 48-atom count as a separate
formal statement, the number of squares in the displayed certificate,
or the higher-dimensional bounds in the preceding section. The accompanying
\href{https://github.com/jjtripodo-lgtm/four-phase-noise-threshold}{Lean project}
contains the checked proof. Registry verification is a separate process.

\paragraph{Disclosure.} AI assistance was used in developing and
checking the proofs, writing the software and drafting this text.

\end{document}